\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={New small values and recursive bounds for colourings of finite projective spaces},
  pdfauthor={Tejasvi Singh Tomar}
}

\newcommand{\PG}{\mathrm{PG}}
\newcommand{\F}{\mathbb{F}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Colourings of finite projective spaces]{New small values and recursive bounds for colourings of finite projective spaces}
\author{Tejasvi Singh Tomar}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $\chi_q(t;n)$ be the least number of colours needed to colour the points of $\PG(n-1,q)$ so that no $(t-1)$-dimensional subspace is monochromatic, and let $\chi_q(n)=\chi_q(2;n)$. We show that $\chi_7(5)=\chi_8(5)=\chi_9(5)=2$ and $\chi_4(6)=3$. Combined with the recursion of Bishnoi, Cames van Batenburg and Ravi, this gives $\chi_7(n)\le\lceil(n+3)/4\rceil$ and $\chi_4(n)\le 2n/5+O(1)$, improving their bounds $2n/7+O(1)$ and $n/2+O(1)$. We extend their recursion to monochromatic subspaces of any dimension, under the condition that the reserved colour class contains no line. Together with computer-found base cases, this gives $\chi_3(3;n)\le\lceil(n+2)/4\rceil$, $\chi_q(3;n)\le\lceil(n+3)/5\rceil$ for $q\in\{4,5\}$, and $\chi_3(4;n)\le\lceil(n+3)/6\rceil$. Equivalently, the vector space Ramsey numbers satisfy $R_3(3;k)\ge4k-1$, $R_q(3;k)\ge5k-2$ for $q\in\{4,5\}$, and $R_3(4;k)\ge6k-2$. Earlier methods yield the linear coefficients $3$, $3$, $4$ and $5$ in these four bounds. All colourings are given explicitly and were checked by independent programs.
\end{abstract}

\maketitle

\section{Introduction}

For a prime power $q$ and integers $t\ge2$ and $n\ge1$, let $\chi_q(t;n)$ be the least number of colours in a colouring of the points of $\PG(n-1,q)$ in which no $(t-1)$-dimensional projective subspace is monochromatic. Equivalently, no $t$-dimensional subspace of $\F_q^n$ has all its $1$-dimensional subspaces of the same colour. We write $\chi_q(n)=\chi_q(2;n)$. Bishnoi, Cames van Batenburg and Ravi~\cite{BCR} observed that
\begin{equation}\label{eq:ramsey}
\chi_q(t;n)\le k \iff R_q(t;k)>n,
\end{equation}
where the $k$-colour vector space Ramsey number $R_q(t;k)$ is the least $n$ such that every $k$-colouring of the points of $\PG(n-1,q)$ has a monochromatic $(t-1)$-space. They proved the subadditivity $\chi_q(t;n)\le\chi_q(t;n-d)+\chi_q(t;d)$ for $1\le d\le n-1$ and, for lines, the stronger recursion
\begin{equation}\label{eq:rec}
\chi_q(n)\le\chi_q(d)+\chi_q(n+1-d)-1\qquad(1\le d\le n-1)
\end{equation}
\cite[Lemmas~1 and~2]{BCR}. Using~\eqref{eq:rec} with known small values, they showed
\begin{itemize}
\item $\chi_q(n)\le\frac12n+O(1)$ for $q\in\{3,4\}$;
\item $\chi_5(n)\le\frac13n+O(1)$;
\item $\chi_q(n)\le\frac2qn+O_q(1)$ for $q\ge7$, using a construction of F\"uhrer and Taranchuk~\cite{FT};
\end{itemize}
see \cite[Theorem~3]{BCR}. For $t\ge3$ they showed $\chi_q(t;n)\le n/t+O_t(1)$ \cite[Theorem~2]{BCR}, i.e.\ $R_q(t;k)>tk-O_t(1)$ \cite[Theorem~4]{BCR}. They also proved a bound based on the Lov\'asz local lemma, which is stronger when $q$ is large \cite[Corollary~3]{BCR}. They asked for the growth of $\chi_q(n)$ for fixed $q\ge3$, and remarked that exact values of $\chi_q(t;n)$ for small parameters can improve the general upper bounds through the recursion~\cite[Section~6]{BCR}.

The known exact values for $q\ge3$ are:
\begin{itemize}
\item $\chi_q(3)=2$ for every $q\ge3$~\cite{Richardson};
\item $\chi_3(4)=\chi_4(4)=3$~\cite{Tallini,Cassetta};
\item $\chi_q(4)=2$ for $q\ge5$~\cite{Rajola};
\item $\chi_3(5)=\chi_4(5)=3$~\cite[Remark~3]{BCR}.
\end{itemize}
A colouring with two colours and no monochromatic line is the same as a \emph{non-trivial blocking set}: a set of points that meets every line and contains no line. Mazzocca and Tallini showed that $\PG(n-1,q)$ has no non-trivial blocking set once $n$ is large in terms of $q$~\cite{MT}. In $\PG(4,q)$ there is none for $q\le4$, since $\chi_q(5)\ge\chi_q(4)=3$ for $q\le4$. The constructions we know of require $q\ge16$~\cite{BE,HSz}; see also Sz\H{o}nyi's survey~\cite{Szonyi}. To our knowledge, the cases $5\le q\le13$ were open.

\begin{theorem}\label{thm:values}
$\chi_7(5)=\chi_8(5)=\chi_9(5)=2$ and $\chi_4(6)=3$. In particular, $\PG(4,q)$ contains a non-trivial blocking set for $q\in\{7,8,9\}$.
\end{theorem}

\begin{corollary}\label{cor:lines}
For all $n\ge2$ we have $\chi_7(n)\le\lceil(n+3)/4\rceil$. Moreover
\[
\chi_4(5m+r)\le 2m+\chi_4(r)\qquad(m\ge0,\ 2\le r\le6),
\]
where $\chi_4(2)=\chi_4(3)=2$ and $\chi_4(4)=\chi_4(5)=\chi_4(6)=3$. Consequently $\chi_7(n)\le\frac14n+O(1)$ and $\chi_4(n)\le\frac25n+O(1)$. By~\eqref{eq:ramsey}, the explicit bounds are equivalent to $R_7(2;k)\ge4k-2$ and $R_4(2;k)\ge\lfloor(5k-1)/2\rfloor$ for all $k\ge2$.
\end{corollary}

The same argument gives $\chi_8(n),\chi_9(n)\le\lceil(n+3)/4\rceil$ for $n\ge2$; for $q=8$ the linear coefficient is that of $\frac2qn$, and for $q=9$ it is weaker than $\frac29$.

For $t\ge3$ we generalise~\eqref{eq:rec}. Let $\chi^*_q(t;d)$ be the least number of colours in a colouring of $\PG(d-1,q)$ with no monochromatic $(t-1)$-space in which at least one colour class contains no line. For $t=2$ every colour class of such a colouring contains no line, so $\chi^*_q(2;d)=\chi_q(d)$.

\begin{theorem}\label{thm:rec}
For every prime power $q$, every $t\ge2$ and every $1\le d\le n-1$,
\[
\chi_q(t;n)\le\chi^*_q(t;d)+\chi_q(t;n+1-d)-1.
\]
\end{theorem}

\begin{theorem}\label{thm:planes}
For all $n\ge2$,
\[
\chi_3(3;n)\le\left\lceil\frac{n+2}{4}\right\rceil,\qquad \chi_4(3;n),\ \chi_5(3;n)\le\left\lceil\frac{n+3}{5}\right\rceil,\qquad \chi_3(4;n)\le\left\lceil\frac{n+3}{6}\right\rceil.
\]
Equivalently, $R_3(3;k)\ge4k-1$, $R_4(3;k)\ge5k-2$, $R_5(3;k)\ge5k-2$ and $R_3(4;k)\ge6k-2$ for all $k\ge1$.
\end{theorem}

For these pairs $(q,t)$ the earlier linear lower bounds come from two methods: $R_q(t;k)>tk-O(1)$~\cite[Theorem~4]{BCR}, and the local lemma combined with subadditivity, as in the proof of~\cite[Corollary~3]{BCR}. Evaluated explicitly (Remark~\ref{rem:lll}), the local lemma gives the linear coefficients $7/3$, $3$, $4$ and $5$ for $(q,t)=(3,3)$, $(4,3)$, $(5,3)$ and $(3,4)$. The earlier coefficients are therefore $3$, $3$, $4$ and $5$, and Theorem~\ref{thm:planes} raises them to $4$, $5$, $5$ and $6$. The improvement is in the linear coefficient: for $k=2$ the local lemma gives $R_5(3;2)\ge9$ and $R_3(4;2)\ge11$, one more than Theorem~\ref{thm:planes}. Using these two colourings in Theorem~\ref{thm:rec} gives $R_5(3;k)\ge5k-1$ and $R_3(4;k)\ge6k-1$ for all $k\ge2$ (Remark~\ref{rem:lll}).

\section{Small values for lines}\label{sec:lines}

\begin{proof}[Proof of Theorem~\ref{thm:values}]
For the lower bounds, one colour is never enough, and $\chi_4(6)\ge\chi_4(4)=3$ by~\cite{Cassetta}, since a colouring of $\PG(5,4)$ restricts to each solid. For the upper bounds we give explicit colourings in the ancillary files:
\begin{itemize}
\item two-colourings of $\PG(4,7)$, $\PG(4,8)$ and $\PG(4,9)$, with $2801$, $4681$ and $7381$ points respectively;
\item a three-colouring of $\PG(5,4)$, with $1365$ points.
\end{itemize}
None of them has a monochromatic line; Section~\ref{sec:comp} explains how this was checked. For $q\in\{7,8,9\}$ either colour class is a non-trivial blocking set.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:lines}]
Taking $d=5$ in~\eqref{eq:rec} and using $\chi_7(5)=2$ gives $\chi_7(n)\le\chi_7(n-4)+1$ for $n\ge6$. The base cases are $\chi_7(2)=2$, $\chi_7(3)=2$~\cite{Richardson}, $\chi_7(4)=2$~\cite{Rajola} and $\chi_7(5)=2$ (Theorem~\ref{thm:values}). By induction, $\chi_7(n)\le\lceil(n+3)/4\rceil$ for $n\ge2$. By~\eqref{eq:ramsey}, $\chi_7(4k-3)\le k$ gives $R_7(2;k)>4k-3$.

For $q=4$, the choice $d=6$ in~\eqref{eq:rec}, together with $\chi_4(6)=3$, yields $\chi_4(n)\le\chi_4(n-5)+2$ for $n\ge7$, which is the displayed bound by induction. Now let $m\ge1$. The display with $m-1$ in place of $m$ gives $\chi_4(5m+1)\le2m+1$ (take $r=6$) and $\chi_4(5m-2)\le2m$ (take $r=3$). By~\eqref{eq:ramsey}, $R_4(2;2m+1)\ge5m+2$ and $R_4(2;2m)\ge5m-1$, that is, $R_4(2;k)\ge\lfloor(5k-1)/2\rfloor$ for $k\ge2$.
\end{proof}

\section{A recursion for subspaces}\label{sec:rec}

\begin{proof}[Proof of Theorem~\ref{thm:rec}]
We follow the proof of~\cite[Lemma~2]{BCR}, replacing lines by $t$-dimensional subspaces.

Write $\F_q^n=\F_q^{n-d}\oplus\F_q^d$, and write $[a:u]$ for the point spanned by $(a,u)\ne0$. Let $U\cong\PG(d-1,q)$ be the set of points $[0:u]$. We write $[u]$ for $[0:u]$. Let $c_U$ be a colouring of $U$ with $\chi^*_q(t;d)$ colours and no monochromatic $(t-1)$-space, and fix a colour $r$ whose class contains no line. For each point $[u]$ of $U$ let $v_u$ be its representative whose first nonzero coordinate is $1$. Define $\tau:\F_q^d\to\F_q$ by
\[
\tau(u)=\lambda \text{ if } u=\lambda v_u \text{ and } c_U([u])=r,\qquad \tau(u)=0 \text{ otherwise (in particular } \tau(0)=0).
\]
Then $\tau(\mu u)=\mu\tau(u)$ for all $\mu\in\F_q$.

Let $c_A$ be a colouring of $A^+\cong\PG(n-d,q)$, the projective space of $\F_q^{n-d}\oplus\F_q$, with $\chi_q(t;n+1-d)$ colours and no monochromatic $(t-1)$-space. Its palette is disjoint from that of $c_U$. Define
\[
c([a:u])=\begin{cases}c_U([u])&\text{if }u\ne0\text{ and }c_U([u])\ne r,\\ c_A([a:\tau(u)])&\text{otherwise.}\end{cases}
\]
This is well defined: in the second case $(a,\tau(u))\ne0$, and $\tau$ is homogeneous. It uses at most $\chi^*_q(t;d)-1+\chi_q(t;n+1-d)$ colours, since $r$ is not used.

Suppose a $t$-dimensional subspace $W\le\F_q^n$ has all its points of colour $\alpha$, and let $\varphi(a,u)=u$.

\emph{Case 1: $\alpha$ is a colour of $c_U$.} Every nonzero $(a,u)\in W$ has $u\ne0$ and $c_U([u])=\alpha$. So $\varphi|_W$ is injective, and all points of the $t$-dimensional subspace $\varphi(W)$ have colour $\alpha$ under $c_U$, a contradiction.

\emph{Case 2: $\alpha$ is a colour of $c_A$.} Every nonzero $u\in\varphi(W)$ has $c_U([u])=r$, because $u=\varphi(w)$ for a point $[w]$ of colour $\alpha$ with $u\ne0$. The class of $r$ contains no line, so $\dim\varphi(W)\le1$.
\begin{itemize}
\item If $\varphi(W)=0$, then $W\le\F_q^{n-d}\oplus0$, and $(a,0)\mapsto(a,0)$ maps $W$ onto a $t$-space of $\F_q^{n-d}\oplus\F_q$ that is monochromatic under $c_A$.
\item If $\varphi(W)=\langle w\rangle$ with $w=v_w$, then every $(a,u)\in W$ has $u=sw$ for a unique $s$, and $\tau(u)=s$. Hence $T(a,u)=(a,\tau(u))$ is linear and injective on $W$, and $T(W)$ is a monochromatic $t$-space of $A^+$.
\end{itemize}
Both are contradictions.
\end{proof}

\begin{lemma}[Cones]\label{lem:cone}
Let $B_0\cup R_0$ be a partition of the points of $\PG(d_0-1,q)$ such that $R_0$ contains no line and $B_0$ contains no $(t_0-1)$-space. Let $m\ge0$, write $\F_q^{d_0+m}=\F_q^m\oplus\F_q^{d_0}$, let $V$ be the set of points $[y:0]$, and let $\pi([y:z])=[z]$ for $z\ne0$. Put $B=V\cup\pi^{-1}(B_0)$ and $R=\pi^{-1}(R_0)$. Then $R$ contains no line and $B$ contains no $(t_0+m-1)$-space. Hence $\chi^*_q(t_0+m;d_0+m)\le2$.
\end{lemma}

\begin{proof}
A line $\ell\subseteq R$ misses $V$, so $\pi$ maps it bijectively onto a line, which would lie inside $R_0$.

Let $X\le\F_q^{d_0+m}$ have dimension $t_0+m$ with all its points in $B$. Then $Y=(X+(\F_q^m\oplus0))/(\F_q^m\oplus0)$ has dimension at least $t_0$. Each point of $Y$ is $\pi$ of a point of $X$ outside $V$, so it lies in $B_0$, a contradiction.
\end{proof}

Cones over blocking sets are classical~\cite{Beutelspacher,Heim}; we include the short proof in the form used here.

\begin{proposition}\label{prop:base}
$\chi^*_3(3;5)=\chi^*_4(3;6)=\chi^*_5(3;6)=2$ and $\chi^*_3(4;7)=2$. In each case there is a partition $B\cup R$ of the points, given in the ancillary files, in which $R$ contains no line and $B$ contains no $(t-1)$-space.
\end{proposition}

Berardi, Beutelspacher and Eugeni~\cite{BBE} call a set of points of $\PG(r,q)$ an $(s,1;0)$-blocking set if it meets every $s$-space and contains no line, and they show that such a set exists exactly when $\max\{s,1\}<r\le f(s,1,q)$ for a function $f$. The class $R$ in Proposition~\ref{prop:base} is a $(t-1,1;0)$-blocking set of $\PG(d-1,q)$. So Proposition~\ref{prop:base} shows $f(2,1,3)\ge4$, $f(2,1,4)\ge5$, $f(2,1,5)\ge5$ and $f(3,1,3)\ge6$, where the dimensions are projective. For comparison, $f(2,1,2)=3$~\cite{BBE}, so the analogue of Proposition~\ref{prop:base} fails for $\PG(4,2)$.

\begin{proof}[Proof of Theorem~\ref{thm:planes}]
In each case below, the values for intermediate $n$ are at most $2$ because the colouring of Proposition~\ref{prop:base} restricts to every subspace. First let $q=3$. Proposition~\ref{prop:base} and Theorem~\ref{thm:rec} with $d=5$ give $\chi_3(3;n)\le1+\chi_3(3;n-4)$ for $n\ge6$. The base cases are $\chi_3(3;2)=1$, $\chi_3(3;3)=2$ and $\chi_3(3;4),\chi_3(3;5)\le2$. The bound follows by induction.

For $q\in\{4,5\}$, Theorem~\ref{thm:rec} with $d=6$ gives $\chi_q(3;n)\le1+\chi_q(3;n-5)$ for $n\ge7$, with $\chi_q(3;2)=1$ and $\chi_q(3;n)\le2$ for $3\le n\le6$. For $q=3$ and $t=4$, the choice $d=7$ gives $\chi_3(4;n)\le1+\chi_3(4;n-6)$ for $n\ge8$, with $\chi_3(4;n)=1$ for $n\le3$ and $\chi_3(4;n)\le2$ for $4\le n\le7$. The Ramsey statements follow from~\eqref{eq:ramsey}.
\end{proof}

\begin{remark}\label{rem:general}
Lemma~\ref{lem:cone} extends any such base case to all larger $t$. Every two-colouring without monochromatic lines is a base case with $t_0=2$. With Theorem~\ref{thm:rec} this gives, for every $t\ge3$:
\begin{itemize}
\item $\chi_q(t;n)\le n/(t+1)+O_t(1)$ for every $q\ge5$, using~\cite{Rajola}, and for $q=3$, using Proposition~\ref{prop:base};
\item $\chi_q(t;n)\le n/(t+2)+O_t(1)$ for $q\in\{4,5,7,8,9\}$, using Proposition~\ref{prop:base} and Theorem~\ref{thm:values}, and for $q=3$ and $t\ge4$.
\end{itemize}
Apart from $q=3$ and $t=4$, the local lemma gives better constants for $t\ge4$, and for $q\ge7$ already at $t=3$; see Remark~\ref{rem:lll}.
\end{remark}

\begin{remark}\label{rem:baer}
Let $q$ be a square and $s\ge1$. A Baer subgeometry $\PG(2s,\sqrt q)$ of $\PG(2s,q)$ contains no line of $\PG(2s,q)$ and meets every $s$-space (see also~\cite{BBE}), so $\chi^*_q(s+1;2s+1)=2$. With Theorem~\ref{thm:rec} this gives $\chi_q(s+1;n)\le n/(2s)+O(1)$; for example $R_q(3;k)\ge4k-O(1)$ for every square $q$. We know of no case in which this beats the other bounds: for $q=4$ and $s=2$, Theorem~\ref{thm:planes} is stronger, and in the other cases we checked, the local lemma is stronger (Remark~\ref{rem:lll}).
\end{remark}

\begin{remark}\label{rem:lll}
Write $\genfrac{[}{]}{0pt}{}{m}{j}_q$ for the number of $j$-dimensional subspaces of $\F_q^m$, and $\theta_t=(q^t-1)/(q-1)$. Applied to a uniformly random $k_0$-colouring, the symmetric local lemma gives a $k_0$-colouring of $\PG(n-1,q)$ with no monochromatic $(t-1)$-space whenever
\[
e\,k_0^{\,1-\theta_t}\,\theta_t\,\genfrac{[}{]}{0pt}{}{n-1}{t-1}_q\le1 .
\]
By subadditivity this yields $R_q(t;k)>(n/k_0)k-O(1)$. For $t=3$, optimising over $k_0$ yields the slopes $7/3$ ($q=3$), $3$ ($q=4$), $4$ ($q=5$) and $17/3$ ($q=7$), compared with $4$, $5$, $5$ and $5$ from Theorem~\ref{thm:planes} and Remark~\ref{rem:general}. For $q=3$ and $t=4$ it gives $5$, compared with $6$ from Theorem~\ref{thm:planes}. The criterion also gives $\chi_5(3;8)\le2$ and $\chi_3(4;10)\le2$. Using these as the colouring of $A^+$ in Theorem~\ref{thm:rec}, together with Proposition~\ref{prop:base}, gives $\chi_5(3;5k-2)\le k$ and $\chi_3(4;6k-2)\le k$ for $k\ge2$, that is, $R_5(3;k)\ge5k-1$ and $R_3(4;k)\ge6k-1$ for all $k\ge2$.
\end{remark}

\section{Computations}\label{sec:comp}

\subsection*{Search}
All colourings were found by local search on the hypergraph whose vertices are the points and whose edges are the forbidden configurations:
\begin{itemize}
\item for Theorem~\ref{thm:values}, the lines, each forbidden to be monochromatic;
\item for Proposition~\ref{prop:base}, the lines, forbidden to lie in $R$, together with the $(t-1)$-spaces (planes for $t=3$, solids for $t=4$), forbidden to lie in $B$.
\end{itemize}
We used simulated annealing with incrementally maintained counts, so each move is evaluated in constant time, followed by a tabu search focused on violated edges. The three-colouring of $\PG(5,4)$ was obtained by tabu search started from an annealed colouring with a single monochromatic line.

\subsection*{Verification}
A colouring is a list of colours of the points of $\PG(n-1,q)$. The points are the nonzero vectors $v=(v_0,\dots,v_{n-1})$ of $\F_q^n$ whose first nonzero coordinate is $1$, ordered by the integer $\sum_{i=0}^{n-1}v_iq^{n-1-i}$, where field elements are read as integer codes: $0,\dots,q-1$ for prime $q$; for $q\in\{4,8\}$ the code $\sum_ic_i2^i$ stands for $\sum_ic_ix^i$ modulo $x^2+x+1$ or $x^3+x+1$; for $q=9$ the code $a_0+3a_1$ stands for $a_0+a_1i$ with $i^2=-1$. Each colouring was checked by at least two programs that enumerate lines differently:
\begin{itemize}
\item lines as $2\times n$ matrices in reduced row-echelon form;
\item lines as spans of pairs of points;
\end{itemize}
The $(t-1)$-spaces in Proposition~\ref{prop:base} were enumerated in two ways: as row-echelon $t\times n$ matrices, and level by level inside $B$, each subspace of $B$ being the span of a smaller one and a point of $B$. The colourings of $\PG(4,7)$ and $\PG(5,4)$ and the four colourings of Proposition~\ref{prop:base} were also checked with separately written programs, together with negative controls.

\subsection*{Limits of the method}
Two cases are suggestive:
\begin{itemize}
\item For $\PG(5,3)$ with three colours, every run stopped at $13$ monochromatic lines: the $13$ lines of one monochromatic plane.
\item For $\PG(4,5)$ with two colours, every run stopped at $47$--$50$ monochromatic lines, all through one point.
\end{itemize}
These are the defects of the construction behind~\eqref{eq:rec} when $A^+$ gets one colour fewer than needed. For example, for $\PG(4,5)$ take $d=4$, a two-colouring of $U=\PG(3,5)$ from~\cite{Rajola} and a constant colouring of the line $A^+$. The monochromatic lines are then exactly the lines joining the point $[1:0]$ to the reserved class. They suggest $\chi_3(6)=4$ and $\chi_5(5)=3$, but we have no proof.

A heuristic count suggests that two-colourings without monochromatic lines are unlikely to exist in $\PG(5,q)$ for $q\in\{7,8,9\}$. If the $L$ lines of a space with $N$ points behaved independently, the expected number of such colourings would be about $2^Ne^{-L/2^q}$. This is at most $e^{-40000}$ for these three spaces, but at least $e^{800}$ for $\PG(4,q)$ with $q\in\{7,8,9\}$.

\begin{question}
Is $\chi_3(6)=4$? Is $\chi_5(5)=3$? Is $\chi_{11}(5)=\chi_{13}(5)=2$? Is $\chi^*_3(3;6)=2$?
\end{question}

\subsection*{Data availability}
The ancillary files contain the eight colourings with SHA-256 checksums, the three verification programs described above, and the local-search programs that found the colourings.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\end{document}